\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,hmargin=26mm,top=23mm,bottom=23mm,headsep=6mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\m}{\mathfrak m}
\newcommand{\A}{\mathcal A}
\newcommand{\OO}{\mathcal O}
\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\len}{\ell}
\newcommand{\bfr}{\mathfrak b}
\newcommand{\ord}{\operatorname{ord}}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\hypersetup{
 pdftitle={The Higher-Dimensional Durfee Conjecture},
 pdfauthor={Rong Du},
 pdfsubject={Milnor number and geometric genus of isolated hypersurface singularities},
 pdfkeywords={Durfee conjecture, Milnor number, geometric genus, adjoint ideal, Cartier operator}}
\title{The Higher-Dimensional Durfee Conjecture}
\author{Rong Du}
\address{School of Mathematical Sciences, Key Laboratory of MEA
(Ministry of Education) and Shanghai Key Laboratory of PMMP,
East China Normal University, Rm.~312, Math. Bldg, No.~500,
Dongchuan Road, Shanghai, 200241, P.~R.~China}
\email{rdu@math.ecnu.edu.cn}
\thanks{The author is sponsored by National Natural Science Foundation of China
(Grant No.~12471040) and Science and Technology Commission of Shanghai
Municipality (Grant No.~22DZ2229014).}
\date{}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{2020 Mathematics Subject Classification}}{}
\makeatother

\begin{document}
\begin{abstract}
We propose a proof of the strict inequality $\mu>N!p_g$ for an isolated
complex hypersurface singularity in $\C^N$, $N\ge4$.
The length of a polar intersection exceeds the Milnor number by the
Milnor number of a general hyperplane section. We control this extra term
by comparing a transverse cut in characteristic zero with a calculation
of Frobenius coefficients on the blowup of the origin. The proof
does not use the surface case.
\end{abstract}
\maketitle

\section{Introduction}

In 1978 Durfee \cite[Conjecture 5.3]{Durfee} asked whether
$6p_g\le\mu$ for an isolated complete intersection surface singularity,
with equality only at a smooth point. Here $\mu$ is the Milnor number
and $p_g$ is the geometric genus. Kerner and N\'emethi \cite{KNC}
found counterexamples in codimension greater than one.
For hypersurfaces the question has a natural extension to higher
dimensions. In his study of the distribution of spectral numbers,
K.~Saito \cite{Saito} proposed that an isolated singular point of a
hypersurface in $\C^N$ should satisfy $\mu>N!p_g$ for $N\ge3$;
see also \cite[(1.1)]{EF}. The factorial involves the ambient
dimension $N$, not the dimension $N-1$ of the hypersurface.

To see why the coefficient cannot be increased, consider the cone over a smooth
hypersurface of degree $m$ in $\mathbb P^{N-1}$. At its vertex
$\mu=(m-1)^N$ and $p_g=\binom{m}{N}$, so that $\mu/p_g$ tends
to $N!$ as $m$ tends to infinity. Yau and Zhang
\cite[Theorem 1.2]{YZ} established the inequality for weighted
homogeneous hypersurfaces. Kerner and N\'emethi
\cite[Theorem 1.1]{KNN} proved it for Newton nondegenerate
hypersurfaces with sufficiently large convenient Newton diagrams.

For $N=3$, Liu \cite{Liu} has announced a proof of $\mu>6p_g$.
In a preprint on complete intersections, Tang
\cite[Corollary 5.4, (5.7)]{Tang} obtains a refinement which,
in the hypersurface case, implies
\[
 \mu-6p_g\ \ge\ \frac12\left(m-2+\sum_{i=1}^{\rho}\frac1{e_i}\right).
\]
Here $m$ is the multiplicity of the surface and $e_1,\ldots,e_\rho$
are the multiplicities of the branches of a general plane section.
The correction is positive even when $m=2$.

For $N>3$, the author proved in \cite[Theorem 1.1]{Du} that
$\mu\ge \frac{N!}{2^N}p_g$. That argument expresses $p_g$ as the colength
of an adjoint ideal and bounds it by means of multiplier ideals.
The factor $2^N$ enters at the last comparison of Hilbert--Samuel
multiplicities: if $J_f$ is the gradient ideal of a defining equation
$f$, then
\[
 N!p_g\le e\big((f)+J_f^2\big)\le e(J_f^2)=2^N\mu
\]
(see \cite[Remark 3.3]{Du}). We retain the description of $p_g$
by the adjoint ideal, but replace this multiplicity estimate by a
comparison of lengths along a general hyperplane.

\begin{theorem}\label{main}
Let $R=\C\{X_1,\ldots,X_N\}$, $\m=(X_1,\ldots,X_N)$ and $N\ge4$.
If $f\in\m^2$ has an isolated critical point at the origin, then
the hypersurface germ $X=(f=0)$ satisfies
\[
                         \mu(X,0)>N!\,p_g(X,0).
\]
\end{theorem}

The theorem imposes no condition on the tangent cone. Its proof
does not use the inequality in lower dimensions.

Choose coordinates $(x_1,\ldots,x_{N-1},z)$ in which $H=(z=0)$ is
general. For the ideal $Q$ generated by the partial derivatives
tangent to $H$, the polar length formula (Lemma~\ref{polar}) gives
\[
 \ell_R R/(f,Q)=\mu(X,0)+\mu(X\cap H,0).
\]
Thus an upper bound for $N!p_g$ by the polar length alone would
leave an unwanted sectional Milnor number on the right.

To account for this term, we estimate both the image and the
cokernel of multiplication by a power of $z$. The two estimates
are made in different rings. On the blowup of the origin, twists
of the adjoint ideal give a sequence of lengths whose first
difference records the geometric genus of the section
(Section~\ref{sec:blow}). In the ambient local ring, varying $H$
gives a lower bound for the length of the cut by $z^r$ modulo a
power of $(f)+Q^2$ (Section~\ref{sec:transverse}).
After reduction to positive characteristic, the Cartier operator
controls the derivatives of the defining equation on the blowup
(Section~\ref{sec:cartier}). In Section~\ref{sec:filtration} we give
$f$ weight two and its tangential partials weight one. With these
weights the two length estimates enter the same inequality
\eqref{combine} at each good prime. Finally, in Section~\ref{sec:num}
we pass to the limit and use the log convexity of the sectional
Milnor numbers. In four variables a further twist on the blowup
is needed to obtain strict positivity.

\subsection*{Notation and preliminaries}
Put $d=N-1$. For a function $g$, write $J_g$ for the ideal generated by its first
partials in its own ambient coordinates. For a module of finite length,
$\len$ denotes its length over the indicated local ring. Set
\[
 M=\mu(X,0)=\len R/J_f,\qquad
 q=p_g(X,0)=\dim_\C(R^{d-1}\tau_*\OO_{\widehat X})_0 ,
\]
where $\tau:\widehat X\to X$ is a resolution that is an isomorphism
off $0$. The germ is normal by Serre's criterion and Gorenstein
because it is a hypersurface. We may suppose $q>0$, since $M\ge1$.

\smallskip\noindent\textit{Choice of coordinates.}
By finite right determinacy for isolated critical points, we can first
make a holomorphic coordinate change so that $f$ is a polynomial.
This preserves $M,q$ and $m=\ord_0(f)$. All sections will be taken
\emph{after} this change. Use a general flag
$H_0=\C^N\supset H_1\supset\cdots\supset H_{N-1}$, with
$\operatorname{codim}H_j=j$ and $0\in H_j$. Write $H=H_1$.
The restriction to the $i$-plane has Milnor number $\mu_i$; set
$\mu_0=1$. Along a general line the order is $m$, so $\mu_1=m-1$.
We use
\[
\begin{gathered}
 s=m-1,\quad b=\mu_{N-1},\quad c=\mu_{N-2},\quad e=\mu_{N-3},\\
 L=M+b,\qquad L'=b+c,\qquad L''=c+e .
\end{gathered}
\]
Teissier's identification with mixed multiplicities and the
Minkowski inequalities \cite{Tei,TeiM} give
\begin{equation}\label{logconvex}
 \frac{\mu_N}{\mu_{N-1}}\ge\frac{\mu_{N-1}}{\mu_{N-2}}
       \ge\cdots\ge\frac{\mu_1}{\mu_0}=s\ge1.
\end{equation}
At the first two steps of the flag we choose the hyperplane coefficients
algebraically independent over a finitely generated field containing
all data fixed at the preceding steps. This is compatible with any
finite list of nonempty open conditions on the flag: include their
defining coefficients in the field and work in affine charts of the
successive parameter spaces. The resolution on the first blowup in
Section~\ref{sec:blow} can be chosen before $H$.

With $H=(z=0)$ as above, write
\[
 h=f|_H,\qquad Q=(f_{x_1},\ldots,f_{x_d}),\qquad
 \bfr=(f)+Q^2 .
\]
All characteristic-zero
lengths can be taken in the algebraic local rings or their completions:
completion preserves finite lengths, and for direct images we may
analytify the same proper resolution.

\subsection*{Two length computations}
\begin{lemma}\label{polar}
One has $\len R/(f,Q)=L$. Applying the same construction to $h$ with
$H_2$, and to $f|_{H_2}$ with $H_3$, gives respectively $L'$ and $L''$.
\end{lemma}
\begin{proof}
Since $R/(Q,z)=\OO_{H,0}/J_h$ has length $b$, the $d$ generators
of $Q$, followed by $z$, are a system of parameters. The ring
$R/Q$ is a Cohen--Macaulay curve ring. The lengths of its quotients
by $z$ and $f_z$ are $b$ and $M$, respectively. Neither element
vanishes identically on a branch. On the normalization of a reduced
branch, with parameter $t$, the derivatives along that branch satisfy
\[
 \frac{d}{dt}f(x(t),z(t))=f_z(x(t),z(t))\,\frac{dz(t)}{dt}.
\]
In characteristic zero the right side is nonzero and has order
$\ord_t f_z+\ord_t z-1$, so $f$ is a parameter too and
$\ord_t f=\ord_t f_z+\ord_t z$. By the associativity formula for
multiplicities, the colength of a parameter on this Cohen--Macaulay
curve is the sum of its orders on the normalized branches, with
each component weighted by the length at its minimal prime.
Summation gives $M+b$, even if the polar curve is nonreduced.
The same argument works down to two ambient variables.
\end{proof}

\begin{lemma}\label{free}
Let $S_0$ be a complete equicharacteristic regular local ring of
dimension $D$ with coefficient field $k$, and $g,V_1,\ldots,V_{D-1}$
a system of parameters of colength $A$. With $V=(V_i)$ one has
\[
 \len S_0/((g)+V^2)^l
 =A\sum_{i=0}^{l-1}\binom{2(l-i)+D-2}{D-1}
 =\frac{A(2l)^D}{2D!}+O(l^{D-1}).
\]
Also $\len S_0/(g,V^n)=A\binom{n+D-2}{D-1}$ for $n\ge1$.
\end{lemma}
\begin{proof}
Map a power series ring in $D$ indeterminates to $S_0$ by the given
parameters. Lifts of a basis modulo the parameters generate $S_0$
over this ring: successively approximate modulo higher powers of the
parameter ideal and use completeness. The parameters are a regular
sequence, so this finite module is free (by Auslander--Buchsbaum),
of rank $A$. In particular the map is injective. In each free
summand the surviving parameter monomials $g^iV^\nu$ for the first
quotient have $2i+|\nu|<2l$. Count them at each $i$ and sum the
leading powers using $\sum_{j=1}^l j^{D-1}=l^D/D+O(l^{D-1})$.
For the second quotient keep $i=0$ and $|\nu|<n$.
\end{proof}
\section{Adjunction and the first blowup}\label{sec:blow}
For a reduced hypersurface $V$ on a smooth variety $U$, take an
embedded resolution $\sigma:Y\to U$ with smooth strict transform $V'$.
By definition
\[
 \Adj_U(V)=\sigma_*\OO_Y(K_{Y/U}-\sigma^*V+V').
\]
Write $Z=\sigma^*V-V'$. Equivalently, by the projection formula,
\begin{equation}\label{adforms}
 \Adj_U(V)\otimes\omega_U=\sigma_*\omega_Y(-Z),\qquad
 \Adj_U(V)\otimes\omega_U(V)=\sigma_*\omega_Y(V').
\end{equation}
The residue sequence
$0\to\omega_Y\to\omega_Y(V')\to\omega_{V'}\to0$
and Grauert--Riemenschneider vanishing for $Y$ and $V'$ give
$R^i\sigma_*\omega_Y(V')=0$ for $i>0$. For nonnormal $V$ factor
the resolution through the finite normalization. Pushing down gives
\[
 0\to\omega_U\longrightarrow\Adj_U(V)\otimes\omega_U(V)
      \longrightarrow\sigma_*\omega_{V'}\to0
\]
(see \cite[Proposition 3.1]{EL}). Compare with the adjunction sequence
$0\to\omega_U\to\omega_U(V)\to\omega_V\to0$. The first vertical
arrow is the identity; the other two are natural inclusions.
Their cokernels agree, so for $V=X$ the length of
$\omega_X/\tau_*\omega_{\widehat X}$ is $\len R/\Adj_U(X)_0$.

For clarity, set $A=\OO_{X,0}$, $M_0=(\tau_*\omega_{\widehat X})_0$
and $D_0=\omega_A/M_0$. Duality for $\tau$ and vanishing for
$\omega_{\widehat X}$ give
$\mathbf R\operatorname{Hom}_A(M_0,\omega_A)
 \simeq(\mathbf R\tau_*\OO_{\widehat X})_0$;
the dimension shifts cancel. As $\omega_A$ is free of rank one and
$d\ge2$, the exact sequence defining $D_0$ gives
\[
 (R^{d-1}\tau_*\OO_{\widehat X})_0
 \simeq\operatorname{Ext}^{d-1}_A(M_0,\omega_A)
 \simeq\operatorname{Ext}^{d}_A(D_0,\omega_A).
\]
The last module is the Matlis dual of the finite length module $D_0$.
Thus $q=\len R/\Adj_U(X)_0$.

Blow up the origin, $\pi:B\to U$, with exceptional divisor $E$,
where $U$ is a neighborhood of zero. Write $F$ for the strict
transform and $D=-E$ for the angular hyperplane class. Set
\[
 \A=\Adj_B(F),\quad I_j=\pi_*\A((m-d+j)D)_0,\quad
                 l_j=\len R/I_j \qquad(j\in\mathbb Z).
\]
These are ideals even at negative twists by extension across the
origin. On a chart with exceptional parameter $t$, membership in
$I_j$ means that $g/t^{m-d+j}$ belongs to $\A$ on pullback.
Since $K_{B/U}=dE$ and $\pi^*X=F+mE$, the composition of resolutions
gives $I_0=\Adj_U(X)_0$, so $l_0=q$.
For this equality one may take an embedded resolution $\rho:Y\to B$
resolving $F+E$ and use $\pi\rho$ for $X$: the relative divisor in
the adjoint formula for $\pi\rho$ is the one for $\rho$ plus
$\rho^*((m-d)D)$. The projection formula then gives the assertion.

\begin{lemma}\label{angular}
Choose $H$ generally. Put $P=l_1-l_0$. Then
\[
 l_j\ge q+jP\quad(j\in\mathbb Z),\qquad P\ge1\quad(q>0).
\]
\end{lemma}
\begin{proof}
The strict transform $\widetilde H$ is a general member of the
basepoint-free angular system, with local equation $z/t$.
It avoids the associated primes of $\OO_B/\A$,
so $z/t$ acts injectively on that quotient.
For all $j$ one has $(I_j:z)=I_{j-1}$. Indeed after division by
the prescribed power of $t$, cancel $z/t$ on the adjoint quotient.
If the expression to be tested has an apparent pole along $E$,
it is regular first at the generic point of $E$ since $z/t$ is a
unit there, and hence everywhere by normality. As $I_{j+1}\subseteq I_j$
by multiplication by $t$ on each chart, it follows that
$l_j-l_{j-1}=\len R/(I_j,z)$ is nondecreasing in $j$.

More explicitly, multiplication by $z$ gives the exact sequence
\[
 0\to R/I_{j-1}\xrightarrow{\,z\,}R/I_j\to R/(I_j,z)\to0 .
\]
Hence $P=\len R/(I_1,z)\ge1$ when $I_0$ is proper. Sum the
successive differences from $1$ to $j$ if $j>0$. If $j<0$,
then $l_0-l_j$ is a sum of $-j$ differences each at most $P$.
\end{proof}
\begin{remark}\label{restriction}
The proof needs only Lemma~\ref{angular}, but one can identify
$P$ with $p_g(h=0)$. Here are the details. Write
$\mathcal L=\omega_Y(F')\otimes\rho^*(\omega_B(F)^{-1})$ for the
defining sheaf of $\A$. A general angular divisor $\widetilde H$
has pullback $H'=\rho^*\widetilde H$ with no exceptional component:
the angular system is basepoint free. Bertini on the strata of
the resolution gives transversality, and $H'$ contains no component
of $F'\cap\operatorname{Exc}(\rho)$. Since $\ord h=m$,
$F|_{\widetilde H}$ is the strict transform of $(h=0)$, with no
additional exceptional component. Its resolved strict transform
is $F'|_{H'}$. Adjunction identifies $\mathcal L|_{H'}$ with
the sheaf defining the corresponding adjoint on $\widetilde H$.
Pushing down the restriction sequence of $\mathcal L$ gives
$\A|_{\widetilde H}=\Adj_{\widetilde H}(F|_{\widetilde H})$:
indeed $R^1\rho_*\mathcal L(-H')=0$ by the vanishing above and
the projection formula, and $z/t$ is regular modulo $\A$.
Applying the same vanishing to $\rho$ and $\pi\rho$ and using Leray
gives $R^1\pi_*(\A\otimes\omega_B(F))=0$. Here
$\omega_B(F)=\pi^*\omega_U(X)\otimes\OO_B((m-d)D)$.
Thus the restriction sequence of $\A((m-d+1)D)$ pushes down to
\[
 0\longrightarrow I_0\xrightarrow{\,z\,}I_1
 \longrightarrow\Adj_H(h)\longrightarrow0 .
\]
Indeed $\OO_B(\widetilde H)\simeq\OO_B(D)$, and on the blowup
of $H$ the initial twist is $m-(d-1)$. Under the identifications
as ideals, the first map is multiplication by $z$ and the last
one is ordinary restriction; these descriptions agree off the origin
and the targets are torsion free on their respective bases. Hence
$P=\len\OO_{H,0}/\Adj_H(h)$, as asserted.
\end{remark}

\section{The transverse length in characteristic zero}\label{sec:transverse}
Write $x_+=\max(x,0)$. Let $p$ be an odd prime (for now just an integer index),
$u=(p-1)/2$, $0\le a\le1$, $r=\lfloor ap\rfloor$. An exponent zero
on an ideal means the whole ring.

\begin{proposition}\label{cut}
In characteristic zero,
\[
 \liminf_{p\to\infty}\frac{N!}{p^N}
          \len R/(\mathfrak b^u,z^r)\ \ge\
 \frac{Na}{2}L'-\frac{N(N-1)a^2}{4}L''.
\]
The estimate also holds on the good fibers of Section~\ref{sec:cartier}.
\end{proposition}

\subsection*{A moving hyperplane}
We give a direct arc argument for the two integral-closure comparisons
used below. In particular, no reduction of a gradient ideal on the
entire ambient space by one fewer generator is assumed.

\begin{lemma}\label{arc}
Let $g=g(X_1,\ldots,X_{D-1},w)$ be a polynomial of order at least
two with an isolated critical point. Write $y=w-\sum_i v_iX_i$
where the $v_i$ are algebraically independent over a field defining
$g$. Set $V_i=g_{X_i}+v_i g_w$, $V=(V_i)$. Then
\[
 J_g|_{y=0}\subseteq\overline{J_{g|_{y=0}}},\qquad
 J_g^2\subseteq\overline{(g)+V^2}.
\]
Here a bar denotes integral closure of an ideal. We take the
hyperplane generally so that the restriction has isolated critical
point.
\end{lemma}
\begin{proof}
Extend the $v_i$ to a transcendence basis of $\C$ over the field
of definition. Each derivation $\delta_i=\partial/\partial v_i$
on the resulting rational function field extends uniquely over
the remaining algebraic extension in characteristic zero.
Apply it coefficientwise to formal series in $t$, fixing $t$.
Thus $\ord_t\delta_i A\ge\ord_t A$, including $A=0$ with order
$+\infty$. No convergence of differentiated series is needed.

Take a nonconstant formal arc through zero. On it write
$\beta=\ord_t(X,y)$ and $\gamma=\ord_t J_g$, taking minima over
generators. We have $\beta\le\gamma<\infty$. Suppose
$\ord_t V>\gamma$; then $\ord_t g_w=\gamma$.
We claim that $\ord_t y=\beta$. If instead $\ord_t y>\beta$,
the identity
\[
 \frac{dg}{dt}=\sum_j V_j\frac{dX_j}{dt}+g_w\frac{dy}{dt}
\]
gives $\ord_t g>\beta+\gamma$. Choose $i$ with $\ord_t X_i=\beta$.
Since $w=y+\sum_jv_jX_j$, differentiation of the value of $g$
on the arc gives
\[
 \delta_i g=\sum_j V_j\delta_i X_j+g_w(\delta_i y+X_i).
\]
All terms except $g_wX_i$ have order strictly greater than
$\beta+\gamma$, and that term has order exactly $\beta+\gamma$.
This contradicts the order bound on $\delta_i g$.
Thus a nonconstant arc lying in $y=0$ cannot satisfy
$\ord_t V>\gamma$. Since $V|_{y=0}=J_{g|_{y=0}}$, this gives
the first comparison on arcs. On any ambient arc with
$\ord_t V>\gamma$, we now know that $\ord_t y=\beta$.
The term $g_w\,dy/dt$ then has strictly smaller order than every
other term in $dg/dt$. Consequently $\ord_t g=\gamma+\beta\le2\gamma$.
If $\ord_t V=\gamma$ the same bound for the order of $(g)+V^2$
already follows from $V^2$. This proves both required order tests.
To see that these tests suffice, work first in the polynomial local
rings. Both ideals on the right are primary to the respective maximal
ideals, the second by Lemma~\ref{polar} applied to $g$. On a
principalization of such an ideal, a failure of the required divisor
inequality is detected by an arc transverse to the offending prime
at a general smooth complex point. Its image is a nonconstant arc
through zero. Conversely the divisor inequalities imply membership
in the pullback ideal at every point, hence integral dependence by
properness and the valuative criterion \cite[Ch.~6]{SH}. The same
integral equations remain valid after completion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cut}]
Write $A_f=(f)+J_f^2$ and take completed rings. Apply
Lemma~\ref{arc} first with $g=f$ and the section $H$ and then
with $g=h$ and the section $H_2$. For the latter step use new
coefficients independent over a field containing the first ones.
In coordinates on $H$ adapted to $H_2=(y=0)$, let $V$ consist
of the $d-1$ partials of $h$ tangent to $H_2$. Put
$C=(h)+V^2\subset\OO_H$, where $\OO_H$ now denotes the completed
local ring. On every arc in $H$, the ideals $J_f|_H$ and $J_h$
have the same order and $J_h^2$ has order at least that of $C$.
In particular
\[
 C\subseteq A_f|_H\subseteq\overline C,\qquad
 (A_f|_H)^u\subseteq C^{u-k_0}\quad(u\ge k_0)
\]
for a fixed integer $k_0$. Indeed, the Rees algebra of $A_f|_H$
is finite over that of $C$, since the integral equations for finitely
many ideal generators homogenize. Take $k_0$ to be the largest degree
of homogeneous module generators and compare degree $u$.

\smallskip\noindent
\emph{The individual layers.}
Use original coordinates $(x,w)$ and write $z=w-\sum_i v_ix_i$.
The $j$th layer of $R/(\bfr^u,z^r)$ for the $z$-adic filtration is
\[
 \frac{z^jR+\bfr^u}{z^{j+1}R+\bfr^u}
 \simeq \OO_H/\big((\bfr^u:z^j)|_H\big),\qquad 0\le j<r .
\]
In fact $z^jg=z^{j+1}g'+b'$ with $b'\in\bfr^u$ is equivalent to
$g-zg'\in(\bfr^u:z^j)$. If $z^j g\in\mathfrak b^u$, then
$z^j g\in A_f^u$. We pass to the full gradient here because $Q$
depends on the chosen hyperplane. In contrast, $A_f^u$ is stable under coefficient
derivations keeping $x,w$ fixed, since it is generated over the
original field. Here $\partial_v^\alpha=\prod_i\delta_i^{\alpha_i}$, with the commuting derivations of the first step. Apply $\partial_v^\alpha$ with $|\alpha|=j$ and
reduce modulo $z$. Only the term in which all derivatives fall on
$z^j$ survives. It gives $(-1)^j j! x^\alpha g|_H\in(A_f|_H)^u$.
Consequently
\begin{equation}\label{jet}
                   \m_H^j g|_H\subseteq C^{u-k_0}.
\end{equation}
Here $\m_H$ is the maximal ideal of $\OO_H$. No such differentiation
will be performed in positive characteristic.

The monomials $x^\alpha$ span the degree-$j$ part, so we can use any linear form $y$ on $H$, even if its coefficients were chosen later.

\smallskip\noindent
\emph{Summing the layers.}
Write $l=u-k_0$ and use $y^j$ in \eqref{jet}.
The length of the $j$th layer is bounded below by
\[
 \len\OO_H/(C^l:y^j)
 =\len\OO_H/C^l-\len\OO_H/(C^l,y^j)
 \ \ge\ \len\OO_H/C^l-j\,\len\OO_H/(C^l,y).
\]
The first length is $L'p^d/(2d!)+O(p^{d-1})$. Indeed the completed
ring is free of rank $L'$ over the parameter power series ring in
$h,V$, by Lemma~\ref{polar} and Cohen--Macaulayness. Modulo $C^l$ one
counts parameter monomials $h^i V^\nu$ with $2i+|\nu|<2l$.
The last length is at most $L''p^{d-1}/(2(d-1)!)+O(p^{d-2})$:
on $H_2$, $C$ contains the equation and the square of the ideal
of the partials tangent to the next general section. Use the same
count in dimension $d-1$ (Lemma~\ref{free}), with $2l=p+O(1)$. In particular the sum is at least
\[
 r\frac{L'p^d}{2d!}-\frac{r(r-1)}2\frac{L''p^{d-1}}{2(d-1)!}
 +O(p^d).
\] Summing and using
$r/p\to a$ and $\sum_{j<r}j=r(r-1)/2$ gives the stated bound.

\smallskip\noindent
\emph{Specialization for the varying powers.}
Finally, choose $k_1$ with $\m^{k_1}\subseteq\mathfrak b$ in
characteristic zero. For each $p$, truncation modulo $\m^{k_1u}$
does not change the length in question. In this finite jet space
take the coefficient matrix of the monomial multiples of generators
of $(\mathfrak b^u,z^r)$. Its rank cannot increase under specialization
from a finitely generated integral subring of $\C$, since vanishing
minors remain zero. Thus the truncated quotient on the closed fiber
has at least the original length, and the full quotient surjects
onto it. This proves the lower bound without requiring simultaneous
flatness for the growing powers.
\end{proof}
\begin{remark}[A second check on the ambient inclusion]
One can recover $J_h^2\subseteq\overline C$ without the second
order comparison in Lemma~\ref{arc}. On the $(d-1)$-dimensional
hypersurface $(h=0)$, the exceptional fiber of the blowup of $J_h$
has dimension at most $d-2$: the ideal is supported at the origin
and its pullback defines a Cartier divisor. In the projective
coordinates of the $d$ partials, the common zero of $d-1$ general
linear combinations is a point outside this fiber. A general
hyperplane of tangential directions gives exactly such a point.
Thus the divided generators of $V$ have no common zero there.
Lifting arcs shows that $V$ and $J_h$ have equal orders on
nonconstant arcs in $(h=0)$.
On a putative violating ambient arc put $e_0=\ord_tJ_h$.
Then $\ord_t h>2e_0$ and $\ord_t V>e_0$, so the remaining partial
has order $e_0$. By Hensel's lemma in $\C[[t]]$, correcting the
last coordinate by a series of order $>e_0$ makes $h$ vanish:
the first Newton correction has order $\ord_t h-e_0>e_0$
and the subsequent corrections have strictly increasing orders.
All partials are unchanged modulo $t^{e_0+1}$. The new arc is
nonconstant since the remaining partial still has finite order,
contradicting the equality on $(h=0)$.
\end{remark}

\section{Cartier on the first blowup}\label{sec:cartier}
Fix $0\le\lambda\le1$ and put
\[
 h_p=\lfloor p\lambda\rfloor,\qquad B_p=sp+h_p .
\]
Work on a good closed fiber of characteristic $p>2$, first before
completion. More precisely, spread out the polynomial, the chosen
flag, the blowup, a resolution of the strict transform, and the
finite list of direct images $\A,I_j$ needed below over a finitely
generated integral $\mathbb Z$-algebra. We may shrink the base to
preserve the smooth models and normal crossings, the adjoint
pushforward descriptions, the indicated finite lengths including
the polar lengths, and regularity of $z/t$ modulo $\A$. These
are generic base change for proper coherent direct images, generic
flatness for a finite list of sheaves and exact sequences, and
finite jet conditions; see \cite[Sections 2.2 and 3.2]{MS}.
Only $-2\le j\le N-1$ are needed. Closed points have finite perfect
residue fields and unbounded characteristics. Below all symbols
refer to their reductions; no vanishing theorem in positive
characteristic is required.

More explicitly, we spread out the embeddings of the ideals as
well as their cokernels. On an affine neighborhood of zero we
can arrange that the finite colength quotients of the $I_j$ are
supported on a fixed infinitesimal neighborhood of the zero section:
a power of $\m$ annihilates each after shrinking. Their lengths are
then fixed by generic freeness. For a fixed polar ideal containing
$\m^w$ in characteristic zero, preserve the ranks of its presentations
modulo $\m^w$ and $\m^{w+1}$. Equality of these two truncated
lengths on a fiber implies containment of $\m^w$ by Nakayama's lemma.
This fixes $L,L',L''$ and we keep the nonzero leading coefficient
on the last line of the flag. The only direct images needed are
those of fixed sheaves, in particular the first identity of
\eqref{adforms} for $\rho$. We do not use any base-change assertion
for the varying Frobenius powers below.

Choose a sequence of such closed points with $p\to\infty$.
It exists since the image of the resulting nonempty open base in
$\operatorname{Spec}\mathbb Z$ is constructible and contains the
generic point. All limits over good fibers refer to this sequence.
Use $R_p$ for the algebraic local ring at the origin, over the
finite residue field $\kappa$, and $S$ for its completion.

\subsection*{A finite Frobenius count}
For an integer $B'$ set
\[
 K_{B'}=\pi_*\big(\A^{[p]}(B'D)\big)_0 ,
 \qquad \A^{[p]}=(g^p:g\in\A).
\]
Since Frobenius is flat on the smooth blowup, $(z/t)^p$ and thus
$z/t$ are nonzerodivisors modulo $\A^{[p]}$. The cancellation in
Lemma~\ref{angular} gives $(K_{B_p}:z^r)=K_{B_p-r}$. In fact, membership of $z^rg$ is tested on each chart by
$(z/t)^r(g/t^{B_p-r})\in\A^{[p]}$. The apparent pole of the
second factor is excluded at the generic point of the exceptional
divisor before cancelling $(z/t)^r$. We have
\begin{equation}\label{cube}
 \len R_p/K_{B_p-r}=
 \sum_{0\le\alpha_i<p}
 l_{\lceil(B_p-r-|\alpha|)/p\rceil-(m-d)} .
\end{equation}
Indeed, in this calculation write $X=(x,z)$ for the coordinate tuple.
Uniquely expand a germ as $\sum_\alpha X^\alpha g_\alpha^p$.
In the chart $z=t,\ x_i=tu_i$ the summand divided
by $t^{B_p-r}$ becomes
\[
       t^{|\alpha|-B_p+r+p j_\alpha}u^{\alpha'}
                 (g_\alpha/t^{j_\alpha})^p,\qquad
       j_\alpha=\lceil(B_p-r-|\alpha|)/p\rceil ,
\]
where $\alpha'$ omits the last component. The new exponents of
$t,u_1,\ldots,u_d$ permute the full Frobenius basis, since with
$\alpha'$ fixed the first exponent determines $\alpha_N$ modulo $p$.
In a localized chart, membership in $\A^{[p]}$ is equivalent to
membership of every Frobenius coefficient in $\A$, by freeness and
uniqueness over the function field. To see the criterion, write any element of the ideal as
$\sum_i a_i^p b_i$ with $a_i\in\A$ and expand $b_i$ in the basis.
The resulting coefficients after taking roots are sums of multiples
of the $a_i$. The converse follows by raising to the $p$th power.
Localization preserves the basis since $1/b=b^{p-1}/b^p$.
Uniqueness in the function field forces even the displayed
fractions to be regular if membership holds. Applying the same argument on
all charts proves \eqref{cube}: the quotient is additively the
sum of the coefficient quotients with scalars twisted by Frobenius,
which preserves their dimensions over the perfect field.

Passing to the completion, set $T=S/K_{B_p}S$. The index in \eqref{cube} is exactly
$N-2-\lfloor(|\alpha|+r-h_p)/p\rfloor$. As $0\le h_p,r\le p$ and $0\le|\alpha|\le N(p-1)$,
this index lies between $-2$ and $N-1$. The mean of $|\alpha|$
is $N(p-1)/2$, while the residue of $|\alpha|+r-h_p$ modulo $p$
is uniform on $\{0,\ldots,p-1\}$, even after fixing the first
$N-1$ coordinates. Thus the mean index is
\[
             \frac{N-3}{2}+\frac{N-1}{2p}+\frac{h_p-r}{p}.
\]
By flatness, the colon equality is unchanged by completion.
Since $\len z^rT=\len R_p/K_{B_p-r}$, Lemma~\ref{angular} applied
also at negative indices gives
\begin{equation}\label{left}
 \liminf_{p\to\infty}p^{-N}\len z^rT
   \ \ge\ q+\left(\frac{N-3}{2}+\lambda-a\right)P.
\end{equation}
\subsection*{The trace and the order of a derivative}
\begin{lemma}\label{hasse}
We have $f^p T=0$. For $0\le k<p$, $j=p-1-k$ and $g$ one of
the displayed partials $f_{x_i}$, the coefficients in the formal direction $W=(W_1,\ldots,W_N)$ of
\[
 \m^{(h_p-k)_+}\,[\xi^j](f^{p-1}g)(X+\xi W)
\]
belong to $K_{B_p}S$. Directions tangent to $H$ suffice.
\end{lemma}
\begin{proof}
We first work before completion. For this argument $U$ denotes a
local equation of $F$, and $\eta$ denotes the coordinate volume form
of a blowup chart. Locally on the blowup write $f=t^m U,\ g=t^s G$. Then
$G\in(U,\partial U)\subseteq\A$. For the first inclusion, the
divided partials on the preceding chart are $U_{u_i}$ and
$mU+tU_t-\sum u_iU_{u_i}$. For the second, the forms for the
partials, after division by $U$, are $d\log U$ wedged with $N-1$
coordinate differentials. Indeed
$(\partial_iU)\eta/U$ equals, up to sign, the wedge of $dU/U$
with all coordinate differentials except the $i$th one.
On a resolution they have at most
logarithmic poles. Along an exceptional prime their residue is zero:
the $N-1$ differentials restrict through a center of dimension
at most $N-2$. This verifies the inclusion in characteristic zero
and it spreads out. Also $U\in\A$.

Cartier on top forms gives $U^{p-1}G\in\A^{[p]}$. To check this,
if $Z$ is the divisor of the pullback of $U$ minus the strict
transform, \eqref{adforms} gives
$\A\eta=\rho_*\omega_Y(-Z)$. Hence for every regular $b_0$ on the chart,
\[
 \rho^*(b_0 U^{p-1}G\eta)
 \in \omega_Y\big(-pZ-(p-1)F'\big)\subseteq\omega_Y(-pZ).
\]
Here the first vanishing along $Z$ comes from $G\eta$ and the
remaining $(p-1)Z$ from $U^{p-1}$.
The Cartier operator is intrinsic on the function field, preserves
regular forms on a smooth model and satisfies $C(a^p\theta)=a C(\theta)$.
Its output therefore vanishes along $Z$ on the resolution.
In coordinates Cartier extracts the Frobenius coefficient indexed by
$(p-1,\ldots,p-1)$ \cite[Section 3.3]{MS}. Explicitly, writing $Y_1,\ldots,Y_N$ for the chart coordinates
and $\mathbf p=(p-1,\ldots,p-1)$, expand
\[
 U^{p-1}G=\sum_{0\le\alpha_i<p}Y^\alpha c_\alpha^p,\qquad
 C\big(Y^{\mathbf p-\beta}U^{p-1}G\eta\big)=c_\beta\eta .
\]
Only the index $\alpha=\beta$ survives, since each exponent must
be congruent to $p-1$ modulo $p$. The same rational form is obtained
upstairs and downstairs by restriction to the common function field.
Using $b_0=Y^{\mathbf p-\beta}$ therefore gives $c_\beta\in\A$
for every $\beta$. This proves the inclusion. Similarly $f^p\in K_{B_p}$
since $mp\ge B_p$ and $U\in\A$.

In the chart, substitute $X+t\xi W$. This replaces $t$ by
$t(1+\xi W_N)$ and $u_i$ by $(u_i+\xi W_i)/(1+\xi W_N)$.
Local denominators stay invertible as formal series in $\xi$.
All coefficients of order $<p$ of a substituted element of
$\A^{[p]}$ are again in $\A^{[p]}$, because $p$th powers have
no intermediate coefficients. As $f^{p-1}g=t^{mp-1}U^{p-1}G$,
we obtain, coefficientwise in $W$,
\[
 t^j[\xi^j](f^{p-1}g)(X+\xi W)\ \in\ t^{mp-1}\A^{[p]} .
\]
Cancel $t^j$ in the chart ring, which is a domain; no cancellation
modulo $\A^{[p]}$ is being used. The resulting coefficient lies in
$t^{mp-1-j}\A^{[p]}=t^{sp+k}\A^{[p]}$. The stated maximal ideal
factor, multiplied \emph{after} differentiation, supplies the
remaining radial powers. This holds on every chart, and the resulting ideal containment extends to $S$.
\end{proof}

\section{The two filtrations}\label{sec:filtration}
Put $B_0=S/(f)$ and use the same notation for images of ideals.
Set $n_k=p-k,\ E_k=(h_p-k)_+$ and $a_k=(2u-2k)_+$.
Recall $2u=p-1$. We will use the following finite inequality:
\begin{equation}\label{combine}
 \len z^rT+\len S/(\mathfrak b^u,z^r)
      \ \le\ \sum_{k=0}^{p-1}\len B_0/Q^{n_k}\m^{E_k}B_0 .
\end{equation}
\subsection*{The domain of the layer map}
For the moment $p$ is fixed. We use a basis over the parameter
ring, not a basis of the quotient $T$.

By Lemmas~\ref{polar} and~\ref{free}, the system $f,Q$ makes $S$ finite free of rank $L$ over the
power series ring in these parameters: finiteness follows by
completeness, and the parameters form a regular sequence.
Give $f$ weight two and each
generator of $Q$ weight one. The ideal $\mathfrak b^u$ consists,
in a free basis, of series supported in weight at least $2u$.
Weights here describe membership in ideals, not a valuation.
Filter its image in $T$ by
\[
 W_k=\operatorname{im}(\mathfrak b^u\cap f^kS\longrightarrow T)
     =\sum_{i\ge k} f^i Q^{a_i}T.
\]
This is a filtration by images of intersections in $S$, not an
assumption that intersections commute with passage to $T$.
Here $W_0=\mathfrak b^uT$, $W_p=0$. Multiplication by $f^k$ gives
a surjection $Q^{a_k}B_0\to W_k/W_{k+1}$, since
$Q^{a_k}\cap fS=fQ^{a_k}$ by the free parameter basis.

For instance, to define the map on an element of $Q^{a_k}B_0$
choose a lift $b_0\in Q^{a_k}S$. A different lift changes $f^kb_0$
by an element of $f^{k+1}Q^{a_k}S\subseteq f^{k+1}Q^{a_{k+1}}S$.
Only the terms at exponent $k$ are needed for surjectivity, and the
formula for $W_k$ follows by grouping the parameter monomials by
their exponent of $f$. The sum can be stopped at $i=p-1$ in $T$.
\subsection*{The kernel of the layer map}
We claim that this map kills $Q^{n_k}\m^{E_k}B_0$.
In Lemma~\ref{hasse} set $W_N=0$ and differentiate in that formal direction, with $j=p-1-k$.
The term hitting $j$ different copies of $f$ is
\[
             \binom{p-1}{j} f^k (\partial_W f)^j g .
\]
Every other term is divisible by $f^{k+1}$ and has weight at
least $2u$. Indeed let $i$ be the number of copies of $f$ hit and
$t_0$ the order of differentiation applied to $g$. Outside the
displayed term one has $i<j$. If $i_1$ copies are hit just once,
then $j-t_0\ge i_1+2(i-i_1)$, so $i_1\ge2i-j+t_0$.
Every one of these $i_1$ factors belongs to $Q$ by tangency.
The $g$ factor contributes weight one when $t_0=0$ and at least
zero otherwise. Hence a lower bound for the weight is
\[
 2(p-1-i)+i_1+\mathbf1_{\{t_0=0\}}
 \ \ge\ 2(p-1-i)+2i-j+t_0+1-t_0=p+k .
\]
This is an ideal containment: a product divisible by
$f^A Q^B$ belongs to $\bfr^u$ whenever $2A+B\ge2u$.
No bound on a higher derivative itself is needed. Multiplying by the
extra factor $\m^{E_k}$ cannot decrease it. The unwanted terms
therefore map to $W_{k+1}$. Extracting coefficients in $W$ gives
all monomials of degree $j$ in the tangential partials since
$j!$ and $\binom{p-1}{j}$ are invertible. Varying $g$ adds one further factor of $Q$.
Thus $j+1=p-k=n_k$ gives exactly the containment in the kernel.
For $j=0$ there are no other terms.

\subsection*{The complementary weights}

It follows, since $a_k\le n_k$, that
\[
 \len W_0\le
 \sum_{k=0}^{p-1}\Big(\len B_0/Q^{n_k}\m^{E_k}B_0
                           -\len B_0/Q^{a_k}B_0\Big).
\]
Indeed the $k$th layer is a quotient of
$Q^{a_k}B_0/(Q^{n_k}\m^{E_k}B_0)$, whose length is the
difference in parentheses. By the free basis the sum of the subtracted lengths is exactly
$\len S/\mathfrak b^u$: at exponent $k$ of $f$ the complementary
weights have $Q$-degree $<a_k$. Finally $S/\mathfrak b^u$ surjects
onto $T/W_0$, hence on the images of $z^r$. The kernel of $z^rT\to z^r(T/W_0)$ is $z^rT\cap W_0$,
of length at most $\len W_0$. Multiplication by $z^r$ on
$S/\bfr^u$ has cokernel $S/(\bfr^u,z^r)$. Therefore
\[
 \len z^rT\le\len W_0+\len S/\mathfrak b^u-
                             \len S/(\mathfrak b^u,z^r),
\]
which proves \eqref{combine}.

\subsection*{Estimating the right hand side}
For $\lambda=0$ the sum on the right of \eqref{combine} is
$L\binom{p+N-1}{N}$ by the parameter formula. For $N=4$ and
$\lambda>0$ we need the following upper bound, normalized by $24/p^4$:
\begin{equation}\label{mixed}
 \limsup_{p\to\infty}\frac{24}{p^4}
 \sum_{k=0}^{p-1}\len B_0/Q^{n_k}\m^{E_k}B_0
       \ \le\ L+6\lambda^2 L'+4\lambda^3 L''+\lambda^4m .
\end{equation}
Here is an elementary calculation. In a ring $B$ in the flag,
for a linear parameter $y$ defining the next section and any
ideal $D'$ of finite colength, multiplication by $y$ yields
\[
 \len B/(D'\m^i)\le\len B/(D'\m^{i-1})+
                     \len B/(D'\m^i,y)\qquad(i\ge1).
\]
Indeed the cokernel of $y:B/(D'\m^{i-1})\to B/(D'\m^i)$ is
$B/(D'\m^i,y)$; injectivity is unnecessary.
Let $B_j$ be the hypersurface ring on $H_j$, for $0\le j\le3$.
For fixed $n\ge1$ put $F_j(i)=\len B_j/(Q^n\m^i B_j)$.
The partials in directions tangent to $H_{j+1}$ restrict on
$H_j$ to the corresponding partials of $f|_{H_j}$. All these
directions lie in $H$, so the restricted $Q$ contains the polar
ideal at that step. By Lemmas~\ref{polar} and~\ref{free},
\[
 F_0(0)=L\binom{n+2}{3},\quad
 F_1(0)\le L'\binom{n+1}{2},\quad F_2(0)\le L''n.
\]
Since $B_3$ has length $m$, $F_3(i)\le m$ for every $i$.
Summing the preceding inequality gives
$F_j(E)\le F_j(0)+\sum_{i=1}^E F_{j+1}(i)$. In particular
\[
 F_2(E)\le L''n+Em,\qquad
 F_1(E)\le L'\binom{n+1}{2}+EL''n+\binom{E+1}{2}m .
\]
Summing once more gives
\[
 \len B_0/Q^n\m^E B_0
 \le L\binom{n+2}{3}+ E L'\binom{n+1}{2}
        +\binom{E+1}{2}L''n+\binom{E+2}{3}m .
\]

The main terms sum to $L\binom{p+3}{4}$. In the other terms use
$n\le p$ and sum over $E=1,\ldots,h_p$. They are bounded above by
\[
 L'\binom{p+1}{2}\binom{h_p+1}{2}
 +L''p\binom{h_p+2}{3}+m\binom{h_p+3}{4}.
\]
Multiply by $24/p^4$ and use $h_p/p\to\lambda$ to obtain \eqref{mixed}.
\section{The numerical conclusion}\label{sec:num}
\begin{proof}[Proof of Theorem~\ref{main}]
Assume $q>0$, since otherwise $M\ge1$ suffices. In particular
$P\ge1$: the proof of Lemma~\ref{angular} gives
$P=\len R/(I_1,z)$ and $I_1\subseteq I_0\ne R$.
Multiply \eqref{combine} by $N!/p^N$. Take lower limits on the
left and an upper limit on the right. The lower limit of a sum is
at least the sum of its lower limits. Inserting \eqref{left}, Proposition~\ref{cut}, and \eqref{mixed} when $N=4$, we obtain
\begin{align}
 M-N!q\ \ge\ &
 N!\left(\frac{N-3}{2}+\lambda-a\right)P-b
       +\frac{Na}{2}(b+c) \notag\\
 &\hspace{3mm}-\frac{N(N-1)a^2}{4}(c+e)-\mathcal E,\label{master}\\
 \mathcal E={}&
 \begin{cases}
 0,&\lambda=0,\\
 6\lambda^2(b+c)+4\lambda^3(c+e)+\lambda^4m,&N=4.
 \end{cases}\notag
\end{align}
We only use $\lambda>0$ in four variables.

\smallskip\noindent\emph{At least five variables.}
For $N\ge5$ take $\lambda=0$ and $a=2/(N-1)$. Then
\[
 M-N!q\ \ge\
 \frac{b-Ne}{N-1}+
 N!\left(\frac{N-3}{2}-\frac{2}{N-1}\right)P .
\]
The coefficient in parentheses is at least $1/2$. If $b\ge Ne$
we are done. Otherwise let $r_i=\mu_i/\mu_{i-1}$. By
\eqref{logconvex} each of $r_{N-2}$ and $r_{N-1}$ is at least
the geometric mean of the first $N-3$ ratios. Thus
\[
 e^{2/(N-3)}=\left(\prod_{i=1}^{N-3} r_i\right)^{2/(N-3)}
 \le r_{N-2}r_{N-1}=\frac be<N .
\]
Since $i(N+1-i)\ge N$, multiplication for $1\le i\le N$ gives
$(N!)^2\ge N^N$. As $N^{3/2}/2>N/(N-1)$, we conclude that
\[
 \frac{N!}2\ge\frac{N^{N/2}}2>
 \frac{N}{N-1}N^{(N-3)/2}>\frac{Ne}{N-1}.
\]
This more than compensates for the negative term.

\smallskip\noindent\emph{Four variables.}
Now $e=s$, $b\ge s^3$, $c\ge s^2$ and $m=s+1$. There is no
room to use the preceding choice of $a$ and $\lambda$. Instead let
\[
                        \lambda=\frac1{10},\qquad a=\frac{11}{20}.
\]
In \eqref{master} the coefficients of $b,c,-s,-m,P$ are respectively
\[
 2a-1-6\lambda^2,\quad 2a-3a^2-6\lambda^2-4\lambda^3,\quad
 3a^2+4\lambda^3,\quad\lambda^4,\quad24(1/2+\lambda-a).
\]
Consequently
\begin{equation}\label{four}
 10000(M-24q)\ge 400b+1285c-9115s-m+12000P .
\end{equation}
Use $P\ge1$, $1285\ge1250$, and $9115s+m\le9200s$ for $s\ge1$.
The resulting cubic has a useful decomposition:
\begin{align*}
 M-24q
 &\ge \frac{s^3}{25}+\frac{s^2}{8}-\frac{23s}{25}+\frac65\\
 &=\frac{3(s+1)}{50}+(s-2)^2\left(\frac{s+4}{25}+\frac18\right)>0 .
\end{align*}
This proves the four-variable case.
\end{proof}

\begin{remark}[A check on the choice of parameters]
For comparison, setting $(\lambda,a)=(1/20,21/40)$ in the same
formula gives
\[
 160000(M-24q)\ge5600b+33220c-132380s-m+96000P.
\]
When $q>0$, the right hand side is at least
$D(s)=5600s^3+33220s^2-132381s+95999$. Here $D(1)=2438$,
and $D(s+1)-D(s)=16800s^2+83240s-93561\ge6479$ for $s\ge1$.
Thus this choice also works.
\end{remark}

\appendix
\section{A check of the Frobenius count for a nonnormal transform}
This example is independent of the proof. Consider the ambient
coordinates $(X_1,\ldots,X_4)$ and
\[
 f=X_1^2+X_2^6+X_3^6+X_4^6 .
\]
We check \eqref{cube} for integer twists $B\ge0$ and $p>3$.
No generality of the coordinate hyperplanes is needed for this
identity. In the chart $X_4=t$, with $v=X_1/t$ and $u_i=X_i/t$
for $i=2,3$, the first strict transform has equation
\[
 U=v^2+t^4 W,\qquad W=1+u_2^6+u_3^6 .
\]
It is singular in codimension one. Blow up $(v,t)$, writing
$v=tv_1$, and then $(v_1,t)$, writing $v_1=tv_2$.
The transforms have equations $v_1^2+t^2 W$ and $v_2^2+W$.
The last is smooth and transverse to $t=0$, since $W=0$ is
smooth. In the other chart of the first blowup the strict transform
misses the new exceptional divisor. In the other chart of the
second the equation is $1+(t/v_1)^2 W=0$, which avoids $t/v_1=0$
and is transverse to $v_1=0$. These charts give an embedded
resolution on this open set.
The two exceptional valuations have weights $(1,1),(2,1)$ on
$(v,t)$. Their relative canonical coefficients over the original
chart are $1,2$, and the orders of $U$ are $2,4$. The adjoint
conditions on $v^it^j$ are therefore $i+j\ge1$ and $2i+j\ge2$,
giving $\A=(v,t^2)$. The same formula holds on the charts for
$X_2$ and $X_3$ by symmetry, while the chart for $X_1$ has unit
adjoint near the exceptional divisor.

For a monomial of degree $n$ with $X_1$-exponent $i$, membership
in $K_B$ is equivalent to $n\ge B$ and either $i\ge p$ or
$n\ge B+2p$. Indeed the local test is divisibility by $v^p$ or
$t^{2p}$ after division by $t^B$. The tests are monomial, so there
is no cancellation between distinct monomials.
Let $\binom nk=0$ for $n<k$. Count all monomials of degree
$<B+2p$, subtract those divisible by $X_1^p$, and restore the
subtracted monomials of degree $<B$. This gives
\[
 \len R_p/K_B=
 \binom{B+2p+3}{4}-\binom{B+p+3}{4}+\binom{B-p+3}{4}.
\]
For $I_j$ the twist is $j-1$ and the two divisibility tests use
$v,t^2$ instead. The same count with threshold $1$ in place of
$p$ gives
\[
 l_j=\binom{j+3}{3}+\binom{j+1}{4}.
\]
In particular $q=1$ and $P=3$. To check the other side of
\eqref{cube} one sums
$l_{1+\lceil(B-n)/p\rceil}$ with multiplicities
$[T^n](1+T+\cdots+T^{p-1})^4$. For example, when $p=5$ and
$B=3$ the nonzero contributions come from $n=0,\ldots,2$,
$n=3,\ldots,7$ and $n=8,\ldots,12$. Thus the sum is
\[
 15l_2+255l_1+320l_0=15\cdot10+255\cdot4+320=1490
 =\binom{16}{4}-\binom{11}{4}.
\]
This checks the ceiling convention without assuming that
the first strict transform is normal.

\section*{Acknowledgement}
The main result of this paper grew out of the author's discussions
with an AI assistant.

\end{document}